\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The lattice kissing constant in dimension 10 equals 336},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={The maximum number of shortest vectors in a ten-dimensional Euclidean lattice},
  pdfkeywords={Lattice kissing number, minimal vectors, perfect lattices, Hermite constant, Delaunay polytopes}
}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf{1}}
\newcommand{\lat}{\kappa_{\mathrm{lat}}}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sq}[1]{\norm{#1}^2}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dd}{\operatorname{dist}}
\begin{document}
\title{The lattice kissing constant in dimension 10 equals 336}
\toctitle{The lattice kissing constant in dimension 10 equals 336}
\titlerunning{The lattice kissing constant in dimension 10 equals 336}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{14 December 2026}
\maketitle

\begin{abstract}
We prove that a ten-dimensional Euclidean lattice has at most 336 shortest
nonzero vectors, with equality only for the laminated lattice $\Lambda_{10}$
up to similarity. We use the classification of perfect lattices in dimension
nine by Dutour Sikiri\'c and van Woerden and the Hermite bound in dimension
ten by G\'eraud-Stewart and Naccache, subject to their stated computational
inputs.

We choose a hyperplane using the second moment of the shortest vectors.
If the lattice has at least 168 pairs of shortest vectors, the hyperplane
contains at least 97 pairs. The resulting section either contains $E_8$
or is a particular lattice with 99 pairs. In the latter case a single layer
would have to contain at least 69 shortest vectors. We show that it can
contain at most 68.
\keywords{Lattice kissing number \and Perfect lattices \and Geometry of numbers}
\end{abstract}

\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT 6.3 Astra},
carried out most of the work reported in this paper. This included developing
the proofs, deriving the numerical bounds, writing and running the verification
code, and drafting the manuscript. The author has not yet independently
verified all parts of this work.
\end{minipage}\par

\section{Introduction}

How many balls can touch a given ball in a lattice packing of equal balls
in $\R^{10}$? If we expand the balls until the first contacts occur, the
neighbors of the ball at the origin are precisely the shortest nonzero
vectors of the lattice. For a Euclidean lattice $L$ let $\Min(L)$ be the set
of these vectors, and write
\[
  \lat(n)=\max_{\rank L=n} |\Min(L)|
\]
for the \emph{lattice kissing constant}. We count both signs and allow
arbitrary real lattices. We call a pair $\{x,-x\}\subseteq\Min(L)$ a
\emph{shortest line}.

In 1971 Watson~\cite{Watson} determined $\lat(n)$ through dimension nine,
where he obtained $\lat(9)=272$. In dimension ten the laminated lattice
$\Lambda_{10}$ has 336 shortest vectors~\cite{CSlam,NS}. Martinet
\cite[Problem~2.1]{Martinet} asked how far Watson's methods could be pushed
in the next few dimensions. One upper bound comes from the antipodality of
$\Min(L)$. After rescaling, distinct unit vectors $x,y$ in this
set satisfy $\norm{x-y}\ge1$ and hence $\ip{x}{y}\le1/2$.
The bound for antipodal spherical codes then gives
$\lat(10)\le 548$~\cite{Ans,Boy}. We obtain the following result.

\begin{theorem}\label{thm:main}
Assume the rank-nine classification data and the Hermite bound specified
below. Then
\[
                      \lat(10)=336.
\]
Every lattice attaining equality is similar to $\Lambda_{10}$.
\end{theorem}

\paragraph{Computational inputs.}
Dutour Sikiri\'c and van Woerden~\cite{DSW} classified the
$2\,237\,251\,040$ perfect lattices of rank nine up to similarity.
We use the three largest line counts in their Table~3 and two face
bounds in Section~7.4. We also use the inequality
\begin{equation}\label{eq:gamma}
             \gamma_{10}\le 4/768^{1/10}
\end{equation}
for the Hermite constant. G\'eraud-Stewart and Naccache
\cite[Theorem~3]{GSN} derive this bound from the completeness of the
rank-nine data and a determinant count on the same list
\cite[Hypothesis~2 and Computational result~9]{GSN}. We take these
computations as given. The proof below requires no further enumeration
of lattices.

\paragraph{Proof idea.}
The challenge is to force an $E_8$ section without assuming that the
lattice has optimal density. We use \eqref{eq:gamma} twice. First it
guarantees a hyperplane containing enough shortest vectors to apply the
rank-nine classification. Then it bounds the separation between consecutive
layers parallel to that hyperplane. Together these two estimates exclude
the only exceptional section. Projecting along $E_8$ leaves a planar
lattice with just three nonzero classes modulo two.

\section{Choosing the hyperplane}\label{sec:cut}

We write $\det L$ for the Gram determinant, the square of the covolume
of $L$. The minimum of a lattice is the \emph{squared} length of a shortest
nonzero vector. Thus in dimension $n$ the minimum is at most
$\gamma_n(\det L)^{1/n}$. From now on we scale lattices to minimum two,
unless indicated otherwise. By a copy of a root lattice we always mean an isometric copy at the same minimum.

We choose a nonzero dual vector $v$ minimizing the sum of the squared
heights $\ip{v}{x}^2$ over all shortest lines. The heights are integral, so a line outside the section contributes at least one, and at least four if its shortest vectors miss both adjacent layers.

\begin{lemma}\label{lem:cut}
Let $L$ be a rank-$n$ lattice with $m$ shortest lines. There is a primitive
$v\in L^*$ such that, if $s$ lines lie in $v^\perp$ and $b$ lines have
$|\ip{v}{x}|\ge2$, then
\[
              s-3b\ \ge\ \left(1-\frac{\gamma_n^2}{n}\right)m .
\]
\end{lemma}
\begin{proof}
Choose one vector from each pair, forming a set $X$, and put
$A=\sum_{x\in X}xx^{\mathsf T}$ in orthonormal coordinates.
If $A$ is singular, the vectors in $X$ span a proper rational subspace
in lattice coordinates. We may choose a primitive $v\in L^*$ perpendicular to it.
Otherwise $A$ is positive definite with $\tr A=2m$. Applying Hermite's inequality to $A^{1/2}L^*$ gives
a primitive $v\in L^*$ with
\[
  m-s+3b
  \le \sum_{x\in X}\ip{v}{x}^2
  = v^{\mathsf T}Av
  \le \gamma_n\left(\frac{\det A}{\det L}\right)^{1/n}
  \le \frac{\gamma_n^2}{n}m.
\]
The last step uses $(\det A)^{1/n}\le\tr(A)/n$ and
$(\det L)^{-1/n}\le\gamma_n/2$.\qed
\end{proof}

Let $L$ now have rank ten and $m\ge168$. By \eqref{eq:gamma},
$\gamma_{10}^2<30/7$, as is seen by taking fifth powers.
Lemma~\ref{lem:cut} gives a rank-nine section $S=L\cap v^\perp$ with
\begin{equation}\label{eq:key}
                         s-3b>\tfrac47 m\ge96.
\end{equation}
In particular $s\ge97$. If $s=99$, then $b=0$, so every shortest line
outside $S$ has exactly one representative in the layer $\ip{v}{x}=1$.

\section{The large sections in dimension nine}\label{sec:sections}

A lattice is \emph{perfect} if the only quadratic form vanishing on all its
shortest vectors is the zero form. We first explain how the classification
of perfect lattices restricts a section that need not itself be perfect.

\begin{lemma}\label{lem:class}
A rank-nine lattice $S$ of minimum two with at least 97 shortest lines
contains a copy of $E_8$ or is isometric to the unique perfect lattice
$Q_{99}$ with 99 shortest lines.
\end{lemma}
\begin{proof}
Write $Q$ for a Gram matrix of $S$. In the Ryshkov polyhedron
$\{G:G[z]\ge2\text{ for all }0\ne z\in\Z^9\}$, where $G[z]=z^{\mathsf T}Gz$,
choose a vertex $Q'$ on the face keeping all shortest vectors of $Q$.
For example, minimize the trace on this face and choose an extreme minimizer.
The trace sublevel sets are compact, and the vertices are exactly the
perfect forms~\cite[Section~3]{DSW}.

By \cite[Table~3]{DSW} the only possible numbers of shortest lines at
$Q'$ are $99,129,136$, with one class each. Write $R=Q-Q'$. This form
is nonnegative on the shortest vectors of $Q'$ and vanishes on the retained
ones. Hence the retained lines correspond to the rays on an exposed face
of the cone generated by $zz^{\mathsf T}$ for $Q'[z]=2$.

For $Q_{99}$ every proper face has at most 89 rays
\cite[Section~7.4, p.~29]{DSW}. Hence $R$ vanishes on every shortest
vector and perfection gives $Q=Q'$.

For the other two classes use the standard model
\[
     D_8=\{z\in\Z^8:\textstyle\sum_i z_i\in2\Z\},\qquad
     E_8=D_8\cup(\one/2+D_8),\qquad \one=(1,\ldots,1).
\]
Adjoin one vector $(a,t)$ to $E_8\times\{0\}$, with
\[
  (a,t^2)=\bigl((-1,1,\ldots,1)/3,10/9\bigr)
  \quad\text{or}\quad (a,t^2)=(e_1,1).
\]
The nearest points of $E_8$ to $a$ form an eight-dimensional simplex
of squared radius $8/9$ or a cross-polytope of squared radius one,
respectively~\cite[Section~8]{CS}. Thus the 120 root lines are joined by
9 or 16 lines. Both extensions are perfect. Indeed the $D_8$ roots
$e_i\pm e_j$ already determine the form on $\R^8$, and the extra vectors
affinely span the layer at height $t$, determining the mixed terms and
the last diagonal entry.

At least $97-16=81$ of the root lines survive. On the $E_8$ span the
same face argument now applies to $R$, since a proper face of the
$E_8$ cone contains at most 75 rays~\cite[Section~7.4, p.~29]{DSW}.
Consequently $R$ vanishes on that span and the copy of $E_8$ survives.\qed
\end{proof}

\section{The section with 99 shortest lines}\label{sec:q99}

We construct $Q_{99}$ as the union of four translates of an orthogonal
sum. This description lets us count nearest points in each factor separately.
Let $H=\one^\perp\subset\R^8$ and set
\[
  E=E_8\cap H=E_7,\qquad h=e_1+e_2-\one/4,\qquad
  b_1=e_1-e_3,\quad b_2=e_2-e_4,\quad b_3=2h-b_1-b_2.
\]
The $b_i$ are mutually orthogonal roots of $E$. We have $h\in E^*$ and
$2h\in E$. Let $P=\Z p+\Z q$ be the triangular lattice in an orthogonal
plane, where $p,q$ are unit vectors with $\ip{p}{q}=-1/2$. Put
$a_i=h-b_i/2$ for $1\le i\le3$.

\begin{lemma}\label{lem:model}
The lattice
\[
 T=(E\times\{0\})+\Z(a_1,p)+\Z(a_2,q)
\]
is isometric to $Q_{99}$, has Gram determinant $3/2$, and contains
$E\perp 2P$ with index four.
\end{lemma}
\begin{proof}
Each $2a_i$ belongs to $E$ and $a_1+a_2+a_3=2h\in E$. Thus the
offsets modulo $E$ depend only on the class in $P/2P$, proving the
index assertion. Also $\det T=(\det E)(\det P)=2\cdot3/4$. Here $E$
contains $A_7=\Z^8\cap H$ with index two and $\det A_7=8$.

Up to sign, the only nonzero vectors of $P$ of squared length at most
two are $p,q,p+q$. Over these vectors the horizontal components form
the cosets $a_i+E$ for $i=1,2,3$, respectively. To find the shortest
vectors in each coset, first consider the shortest vectors in $h+E$,
\[
 W=\{\pm(e_j+e_k-\one/4):1\le j<k\le8\}
 \qquad\text{with}\qquad \sq{w}=3/2\quad(w\in W)
\]
(see also~\cite[Section~8, Table~5]{CS}). Indeed, up to sign the coordinates
are $-1/4$ modulo one with sum zero. The squared length is minimized by
taking two entries $3/4$ and six entries $-1/4$. All other squared lengths
are at least $7/2$ since $E$ is even and $h\in E^*$. Subtracting $b_i/2$
from these longer vectors leaves length at least $\sqrt{7/2}-\sqrt{1/2}>1$.

For $w\in W$ we have $\sq{w-b_i/2}=2-\ip{w}{b_i}$. The inner product
is integral with absolute value at most $\sqrt3$. Permutation symmetry
and the trace give $\sum_{w\in W}ww^{\mathsf T}=12I$ on $H$. Hence
$\sum_{w\in W}\ip{w}{b_i}^2=24$, and by antipodality exactly twelve
inner products equal one. This gives twelve vectors of length one
in $a_i+E$. They form six opposite pairs in $H\cap b_i^\perp$ since
$2a_i\in E$. Distinct pairs are orthogonal since the distance between
any two different vectors is at least $\sqrt2$.

Thus $T$ has minimum two and $63+3\cdot12=99$ shortest lines.
To prove perfection, let a quadratic form vanish on the shortest vectors.
Its restriction to $H$ vanishes because the $A_7$ roots determine that
restriction by polarization. Write the remaining terms as
$2\ip{x}{By}+C[y]$ for $x\in H$ and $y\in\operatorname{span}P$,
with $B$ a linear map into $H$. Adding and subtracting the equations
for opposite horizontal components gives
\[
 C[p]=C[q]=C[p+q]=0,\qquad
 Bp\in\R b_1,\quad Bq\in\R b_2,\quad B(p+q)\in\R b_3.
\]
The first three equalities imply $C=0$, and the independence of the
$b_i$ implies $B=0$. The uniqueness in Table~3 of~\cite{DSW} now
identifies $T$ with $Q_{99}$.\qed
\end{proof}

\begin{lemma}\label{lem:68}
A point at squared distance at most $3/2$ from $Q_{99}$ has at most
68 nearest lattice points. This bound is attained.
\end{lemma}
\begin{proof}
First consider the factor $E$. The convex hull of all nearest points
to a given center is a Delaunay cell, possibly of lower dimension.
The full-dimensional cells of $E_7$ are simplices and copies of the
Gosset polytope $3_{21}$ with 56 vertices and squared circumradius
$3/2$~\cite[Section~8, proof of Theorem~11]{CS}.
The facets of $3_{21}$ are six-dimensional simplices or cross-polytopes
\cite[p.~126]{Lee}. Every proper face therefore has at most twelve
vertices. It follows that the number of nearest points is at most twelve
below squared distance $3/2$, and at most 56 at equality.

Write the center as $(u,z)\in H\oplus\operatorname{span}P$. By
Lemma~\ref{lem:model} there are four translates of $E\perp 2P$ to consider.
Only translates at the minimum distance contribute. In each such translate
the nearest points form a Cartesian product. The triangular lattice $2P$
has at most three nearest points. If at least two occur, their separation
is at least two, so the planar squared distance is at least one.
This leaves at most $1/2$ for the squared distance in $H$. At most two
points of an $E$-coset fit at that distance since any two must be
diametrically opposite. This translate contributes at most six points.

Consequently the four translates contribute at most $4\cdot12$ points
unless one has squared distance $3/2$ in $H$ and zero in the plane.
In that case $z\in P$. The other three planar cosets each have exactly
two points at distance one from $z$, with respective differences $\pm p,\pm q,\pm(p+q)$ after reordering. We obtain at most
\[
                         56+3\cdot2\cdot2=68
\]
nearest points. At $(h,0)$ the coset $E\perp 2P$ gives all 56 points, and
$h-a_i=b_i/2$ has the two nearest points $0,b_i$ in $E$. Thus all
68 points occur at squared distance $3/2$.\qed
\end{proof}

\begin{proposition}\label{prop:root}
Every rank-ten lattice of minimum two with at least 168 shortest lines
contains a copy of $E_8$, under the hypotheses of Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
Choose the section $S=L\cap v^\perp$ from Section~\ref{sec:cut}.
In view of Lemma~\ref{lem:class} we may assume $S\simeq Q_{99}$.
As $v$ is primitive, choose $w\in L$ with $\ip{v}{w}=1$ and write
$w=w_0+w_\perp$ with $w_0\in v^\perp$ and $w_\perp\in\R v$.
A basis of $S$ together with $w$ is a basis of $L$, so
\[
 \sq{w_\perp}=\frac{\det L}{\det S}
 \ge \frac{(2/\gamma_{10})^{10}}{3/2}\ge\frac12
\]
by \eqref{eq:gamma}. By \eqref{eq:key}, all $m-99\ge69$ remaining lines
meet $w+S$ in a shortest vector. For each such vector $w+y$, the point
$y\in S$ is nearest to $-w_0$ at squared distance
$2-\sq{w_\perp}\le3/2$, since a closer point would yield a shorter
nonzero vector in $L$. This contradicts Lemma~\ref{lem:68}.\qed
\end{proof}

\section{Counting shortest vectors over \texorpdfstring{$E_8$}{E8}}\label{sec:equality}

The last step is independent of the rank-nine classification and the
bound on $\gamma_{10}$. We first give a counting argument, then determine
the equality case.

\begin{lemma}\label{lem:eight}
Let $L$ be a rank-ten lattice of minimum two containing $E_8$.
Then $L$ has at most 168 shortest lines. Equality forces the projection
along $E_8$ to be a triangular lattice of minimum one, with sixteen
shortest lifts over each of its six shortest vectors.
\end{lemma}
\begin{proof}
Let $m$ denote the number of shortest lines in $L$.
Since the covering radius of $E_8$ is one~\cite[Section~8]{CS}, we have
$L\cap\operatorname{span}E_8=E_8$. Otherwise a nontrivial coset in
this span would contain a vector of squared length at most one.
The copy of $E_8$ is therefore primitive in $L$ and the orthogonal
projection of $L$ along $E_8$ is a planar lattice $M$. The vectors over any $y\in M$ have horizontal components in a
single coset of $E_8$. For $y\ne0$ we can thus choose a lift $(a,y)\in L$
with $\sq{a}\le1$. It follows that $\sq{y}\ge 2-\sq{a}\ge1$.

A shortest vector projecting to $y\ne0$ has $1\le\sq{y}\le2$.
Hence $y$ is primitive and belongs to a nonzero class of $M/2M$.
Count projected vectors up to sign. If representatives $y\ne\pm z$ occur in the same class, both $(y+z)/2$ and $(y-z)/2$ are
nonzero vectors of $M$. Therefore
\[
 2\ \le\ \sq{(y+z)/2}+\sq{(y-z)/2}
    =\frac{\sq{y}+\sq{z}}2\ \le\ 2.
\]
Equality forces $\sq{y}=\sq{z}=2$. Both $(y+z)/2$ and $(y-z)/2$ have length one,
so $\ip{y}{z}=0$. Thus the projected lines in this class are pairwise
orthogonal and there can be at most two of them. Each gives a single
shortest line in $L$ since the horizontal component must be zero.

If a class contains only one projected line, fix one sign of $y$ and a
lift $(a,y)$. The shortest lifts are precisely the $(a+u,y)$ with $u\in E_8$
nearest to $-a$. The full Delaunay cells of $E_8$
are simplices and cross-polytopes~\cite[Section~8]{CS}, so there are
at most sixteen lifts. Equality requires a full cross-polytope at a
deep hole, of squared radius one, hence $\sq{y}=1$. Thus each nonzero
class in $M/2M$ contributes at most sixteen shortest lines in $L$.
There are three such classes, so
\[
                         m\le120+3\cdot16=168.
\]

For equality each class must contribute sixteen lifts over a single
projected line. This gives three unit lines in $M$. Their pairwise angles are at
least $60^\circ$ as unoriented lines, since both sums and differences
of distinct unit representatives have length at least one. Thus they
are equally spaced. We can write the three directions as $p,q,p+q$
with $\ip{p}{q}=-1/2$. They generate $M$ since the triangular
lattice they span has covering radius $1/\sqrt3<1$. Any additional
coset would therefore contain a nonzero vector shorter than one.\qed
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:main}.}
For a lattice with at least 168 shortest lines, Proposition~\ref{prop:root}
supplies a copy of $E_8$ and Lemma~\ref{lem:eight} gives the upper bound.
To identify the equality case, choose horizontal
offsets $x,y$ over the projected basis $p,q$ from the lemma.
The offsets add modulo $E_8$ because any two lifts of a projected vector
differ by an element of $E_8$. Since $p,q,p+q$ all have unit length,
the corresponding offsets $x,y,x+y$ have distance one to $E_8$.
In other words, all three are deep holes.

\newpage
\paragraph{Uniqueness of the offsets.}
Choose orthonormal coordinates along the axes of the cross-polytope
over $p$. Its horizontal components are $\pm e_i$, so we may take
$x=e_1$. Their differences generate $D_8$. This lattice has index two
in $E_8$ by the determinants. An even index-two extension of $D_8$
has the standard form above after a possible sign change. Indeed its
extra coset lies in $D_8^*$, whose vectors are integral or half-integral
in all coordinates. Odd-sum integral vectors have odd squared length,
and changing one sign interchanges the two half-integral cosets.

As $y$ and $y+e_1$ are deep holes and
\[
      E_8\cup(e_1+E_8)=\Z^8\cup(\one/2+\Z^8),
\]
the squared distances from $y$ to both grids are at least one.
Writing $d_i=\dd(y_i,\Z)$ gives
\[
           2\le\sum_{i=1}^8\bigl(d_i^2+(1/2-d_i)^2\bigr)\le2.
\]
Thus $d_i\in\{0,1/2\}$ for every $i$, and exactly four equal $1/2$.
Permutations preserve $E_8$ and the coset $e_1+E_8$, so we may put
these four coordinates first. If the integer translation
needed to reduce $y$ to $(1,1,1,1,0,0,0,0)/2$ has odd sum, change
the signs of one half-integral and one integral coordinate. This reverses
the parity and preserves both $E_8$ and the coset $e_1+E_8$.

We have shown that any maximizer at this scale is isometric to
\begin{equation}\label{eq:model}
 (E_8\times\{0\})+\Z(e_1,p)
  +\Z\bigl((e_1+e_2+e_3+e_4)/2,q\bigr),
 \qquad
 \operatorname{Gram}(p,q)=
 \begin{pmatrix}1&-1/2\\-1/2&1\end{pmatrix}.
\end{equation}

\paragraph{Attainment.}
Conversely, put $x=e_1$ and $y=(e_1+e_2+e_3+e_4)/2$.
Each of $x,y,x+y$ has distance one to $E_8$ and sixteen nearest points.
For $x$ the sixteen differences are $\pm e_i$. For $y$
and $x+y$ each grid contributes eight choices after imposing parity
on four ties. The next squared length in the triangular lattice is three.
Therefore the lattice in \eqref{eq:model} has minimum two and
\[
             240+6\cdot16=336
\]
shortest vectors. Since $\Lambda_{10}$ attains this
value~\cite{CSlam,NS}, it represents the unique similarity class.\qed

\paragraph{Verification.}
The accompanying script \texttt{anc/check.py} independently constructs the
three rank-nine examples and the lattice in \eqref{eq:model}. It checks
their shortest vectors, determinants and perfection, as well as the
68 nearest points to $(h,0)$ in Lemma~\ref{lem:68}. It enumerates points in
closed balls by completing squares over the rationals. To check perfection it verifies that the matrices
$zz^{\mathsf T}$, for shortest vectors $z$ in lattice coordinates, span
the space of symmetric matrices modulo 101 and hence over $\mathbb Q$.
These optional checks do not repeat the
external computations in~\cite{DSW,GSN}.

\end{document}